\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={The value of scores in the multiple-choice secretary problem}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\G}{\mathcal G}

\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}

\newcommand{\card}{\mathrm{val}}
\newcommand{\ord}{\mathrm{rank}}
\newcommand{\C}{C_{\card}}
\newcommand{\K}{C_{\ord}}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\reg}{\mathcal L}
\begin{document}
\begin{center}
{\Large\bfseries\color{ink}The value of scores in the\\[2pt]
multiple-choice secretary problem\par}
\vspace{7pt}
{\small Research manuscript \quad $\cdot$ \quad 27 December 2026}
\end{center}
\begin{abstract}
A player selects at most $k$ items from a uniformly permuted list,
competing for the sum of its $k$ largest values. We characterize
the leading constants in the optimal competitive loss for players
who observe values and for players who observe only relative ranks.
Both losses are asymptotic to a positive constant times $k^{-1/2}$.
The value constant is strictly smaller, by at least $1/200$.
We express it as a minimax risk for observing a Brownian bridge
with unknown endpoint, with a truncation bound and finite
approximations. The rank constant is given by a scalar differential
equation and equals the first positive zero of $J_0$ divided by
$\sqrt{2\pi}$. The reduction to the bridge experiment learns the local
value profile from an initial sample while continuing to make
selections. A random choice of reference rank controls selection
bias, and a separate reserve protects arbitrarily large values.
\end{abstract}

\section{Results}

Fix $n\ge k$. An adversary chooses a list of nonnegative real
numbers with positive sum. In a uniformly random permutation a
player accepts or rejects each observation on arrival. Decisions
are irrevocable and at most $k$ acceptances are allowed. The
benchmark $\mathrm{OPT}$ is the sum of the $k$ largest numbers.
The player knows $n,k$ and may randomize. A value player observes
the current number. A rank player observes only its rank among
the numbers so far. We break ties by independent continuous marks,
or equivalently by a uniform order within each tied class.

For $b\in\{\card,\ord\}$ write
\[
 R_b(k)=\inf_{n\ge k}\ \sup_{\pi\text{ of type }b}\
              \inf_{\text{lists}}\frac{\E_\pi[\mathrm{reward}]}{\mathrm{OPT}} .
\]
Ties cause no issue for the value player, who can attach the marks.
The worst-case rank analysis also holds on strictly ordered inputs.
For either model we may work at arbitrarily large $n$. To run
a longer-horizon rule on a shorter list, interleave fictitious
zeros uniformly, ranking them below genuine items and consuming
a slot if the simulated rule selects one. A rank player can maintain
these comparisons. This proves monotonicity in the horizon.

\begin{theorem}\label{main}
There are constants $\C,\K$ such that
\[
  R_b(k)=1-\frac{C_b+o(1)}{\sqrt k},
  \qquad 0<\C\le\K-\frac1{200}.
\]
Put $\sigma(t)=\sqrt{(1-t)/t}$ and let $q$ solve
\begin{equation}\label{ode}
 q'(t)=-\sigma(t)-\frac1{2q(t)},\qquad q(1)=0,\quad q(t)>0\quad(t<1).
\end{equation}
Then $\K=q(0)/\sqrt{2\pi}=j_{0,1}/\sqrt{2\pi}$, where $j_{0,1}$
is the first positive zero of the Bessel function $J_0$.
The value constant is given by
\eqref{cardconstant} below.
\end{theorem}

Here is the experiment defining the second constant. For an integer
$B\ge1$, let $\G_B$ consist of nondecreasing concave $1$-Lipschitz
functions $G:[0,B]\to\R$ with $G(0)=0$. The player knows $G$.
An unknown $d\in[0,B]$ specifies a process
\[
 Y_t=td+\mathbb B_t,\qquad 0\le t\le1,
\]
where $\mathbb B$ is a standard Brownian bridge, with covariance
$\min(s,t)-st$. A randomized progressively measurable rate
$a_t\in[0,B]$ uses the observations through $t$ and independent
randomness. Its loss is
\begin{equation}\label{loss}
 \reg_G(d,a)=G(d)-\int_0^1G(a_t)\,dt+
                  \pos{\int_0^1a_t\,dt-d}.
\end{equation}
This lies in $[0,B]$ by concavity, monotonicity and the slope bounds.
Set
\begin{equation}\label{cardconstant}
 C(B)=\sup_{G\in\G_B}\ \inf_a\ \sup_{0\le d\le B}\E_d\reg_G(d,a),
 \qquad \C=\sup_{B\ge1}C(B).
\end{equation}
Extending $G$ constantly to the right and clipping larger actions
shows that $C(B)$ is nondecreasing.

\begin{theorem}\label{approx}
For all sufficiently large $B$,
\[
  C(B)\le\C\le C(B)+O(B^{-1/3}\sqrt{\log B}).
\]
Replacing continuous play by $m$ equal intervals, with actions
chosen using the observations at their left endpoints, increases
$C(B)$ by at most $B/m$. The resulting problem admits finite
linear programming approximations of arbitrary accuracy.
\end{theorem}

The number $d\sqrt{k}$ represents the seats remaining if every
item above a reference value is taken. In the next $B\sqrt k$
ranks the rescaled value sum approaches $G$. On a time interval
of length $h$, selecting the best $ha\sqrt k$ items in this
part of the list yields about $h\sqrt k\,G(a)$. An excess seat
costs at most one unit after normalization in the upper bound.
On the lower-bound lists it costs exactly one.

\paragraph{Background.}
Kleinberg \cite{K} obtained the sharp order $1-\Theta(k^{-1/2})$
in the value problem and applied the result to online auctions.
Qiao and Zhang \cite{QZ} attain this order with logarithmic memory.
For the relative-rank objective of counting selected top items,
Chan, Chen and Jiang \cite{CCJ} analyze optimal thresholds at
fixed selection and target counts in the long-horizon limit.
We take both counts equal and diverging. The separation here is
for a numerical sum objective. For objectives determined entirely
by the order, see Gravin, Sun and Tang \cite{GST}. The adversarial
list in our model carries no known sampling distribution.

Sections~\ref{grid}--\ref{lift} establish the value formula.
Section~\ref{ranks} identifies the rank constant. The same
differential equation yields a feasible bridge policy in
Section~\ref{gap}, where a modification using the observed
profile proves a strict improvement.

\section{Time discretization and the statistical experiment}\label{grid}

Let $t_i=i/m$, $0\le i\le m$. In the left game, action $a_i$ on
$(t_{i-1},t_i]$ uses the grid observations up to $t_{i-1}$. In the
right game it may use observations up to $t_i$. Denote the two
values for a fixed profile by $V^-_m(G),V^+_m(G)$, respectively,
and the continuous value by $V(G)$.

\begin{lemma}\label{gridlemma}
For every profile,
\[
 V^+_m(G)\le V(G)\le V^-_m(G)\le V^+_m(G)+B/m.
\]
\end{lemma}
\begin{proof}
Given consecutive endpoints, the intervening path is linear
interpolation plus an independent rescaled bridge, regardless of
$d$. A right player can simulate these paths as needed, run the
continuous policy and use its interval averages. Jensen's inequality
only increases the integrated reward at fixed total. Conversely
a left player can play zero first and delay every right action
by one interval, losing at most $B/m$ in reward and decreasing
the overflow term.
\end{proof}

\paragraph{Finite approximation.}
Only the left game needs discretization. At fixed $m\ge2$ its
observation vector $(Y_{t_i})_{1\le i<m}$ is a nonsingular Gaussian
with fixed covariance and a mean on a compact segment. On this
segment its distribution is Lipschitz in $d$ in total variation
(by integrating the directional derivative of the density).
The loss at fixed actions changes by at most $2|\Delta d|$ and
by at most $2\|\Delta G\|_\infty$ under profile changes.
Consequently finite nets in $d,G$ suffice, uniformly in the
strategy. A profile net can be made by interpolating on a uniform
mesh and rounding the successive slopes down on a second mesh.
Rounding actions by at most $\delta$ costs at most $2\delta$.

Truncate the observation coordinates to a large box, with one
overflow symbol per coordinate, and use small equal bins inside.
Adding independent uniform jitter within each ordinary bin recovers
the original joint law to arbitrarily small total variation error,
uniformly in $d$. Indeed off the box the error is bounded by the
Gaussian tail probability, while inside it is bounded by the box
volume times the maximum density oscillation on a bin product.
This simulation is sequential. A finite game remains for each
profile, with mixed strategies over finite decision trees and an
opponent choosing a grid point $d$. The minimax problem is a
linear program using Gaussian bin probabilities. These arguments
also give a finite family of left rules indexed by a profile net,
with uniformly near-optimal worst-case loss. One may extend a
rule to nearby profiles by mixing net rules with continuous weights
supported within twice the net radius, for example normalized
positive parts of twice the radius minus distance. These weights
are uniformly continuous. This detail will allow estimated
profiles in Section~\ref{lift}.

\paragraph{Observation by counts.}
Assign independent uniform times in $[0,1]$ to the items. In an
actual stream these can be generated by assigning independent
uniform order statistics to the successive positions. If there are
$h=k-d\sqrt k$ distinguished items, let $H_t$ count them by time
$t$. The observations of interest are
\begin{equation}\label{obs}
  Y^{(k)}_t=(kt-H_t)/\sqrt k .
\end{equation}

\begin{lemma}\label{clt}
For fixed $m,B$, at the $m-1$ interior grid points, the vector
in \eqref{obs} with independent uniform jitter in centered cells
of width $1/\sqrt k$ converges in total variation to the grid law
of $Y$, uniformly over $0\le d\le B$ with integral $h$.
Rounding the Gaussian observations to the corresponding grid
recovers the unjittered experiment up to $o(1)$ in total variation.
\end{lemma}
\begin{proof}
The $m$ increments of $H$ have multinomial probabilities
$h!m^{-h}/\prod_i l_i!$. On $|l_i-h/m|\le A\sqrt h$, Stirling's
formula and expansion of $x\log x$ give, uniformly for fixed $A,m$,
\[
 \frac{m^{m/2}}{(2\pi h)^{(m-1)/2}}
 \exp\left(-\frac m{2h}\sum_{i=1}^m(l_i-h/m)^2\right)(1+o(1)).
\]
Passing to the first $m-1$ cumulative counts has unit determinant.
After rescaling, the density is the Gaussian density with mean
$(t_i d)_i$ and covariance $h/k$ times the bridge covariance,
up to uniform $o(1)$ on compact sets. The sign of the centered
increments is immaterial. The complement costs $O_m(A^{-2})$
by the second moments. Now $h/k\to1$ uniformly. The cells
are centered at $(kt_i-\mathbb Z)/\sqrt k$, independently of
$d$, so rounding is a coordinatewise operation.
\end{proof}

\section{Lists forcing the bridge risk}\label{hard}

Write $D_b(k)=\sqrt k(1-R_b(k))$. We first show
\begin{equation}\label{lower}
 \liminf_k D_{\card}(k)\ge C(B)\qquad\text{for every fixed }B .
\end{equation}
Fix $G\in\G_B$, put $s=\sqrt k$, $b=\lfloor Bs\rfloor$,
$n=k^4$ and let $d\in\{0,1/s,\ldots,b/s\}$. Use
\begin{itemize}
\item $h=k-ds$ items of value one,
\item a band of $b$ items with values
$w_i=s[G(i/s)-G((i-1)/s)]$, $1\le i\le b$,
\item $n-h-b$ zeros.
\end{itemize}
The band values decrease weakly from at most one to at least zero.
Even when some values coincide we can disclose the group and the
index within the band to the player. The offline value is
$h+sG(d)\le k$.

Give a decision maker all arrivals in each of $m$ equal time
intervals at the end of that interval, including their order, and
allow decisions for that interval then. This information permits
simulation of any ordinary policy. If $s A$ band items are taken
in total, at most $h-s(A-d)_+$ ones outside the band can be taken.
For interval $i$ let $a_i$ be $m/s$ times its band acceptances,
clipped to $B$. Uniformly over policies, the total band reward
divided by $s$ is at most
\[
  \frac1m\sum_{i=1}^m G(a_i)+o_{L^1}(1).
\]
Indeed for each interval, the number from each prefix of the band
differs from its mean by at most $O_{L^1}(\sqrt b)$ simultaneously
over prefixes, by the martingale maximal inequality in the band
index. The weighted sums have the same bound by summation by parts.
The best given count is a prefix within that interval. Both rounding
and any clipped excess thus cost $o_{L^1}(s)$ in unscaled reward.
Since $A\ge m^{-1}\sum_i a_i$, scaled regret relative to $k$ is
bounded below by the expected right-game loss up to $o(1)$.

We give the information comparison explicitly. A right player
in the Gaussian game rounds the interior observations using
Lemma~\ref{clt}. At the final time it knows $d=Y_1$, so it can
complete the counts. It generates all band times independently.
Interior cumulative zero counts can be simulated as if there were
$n-k-b$ zeros. Changing their total by at most $Bs$ changes the
interior count law by $o(1)$ in total variation. To see this,
apply the multinomial estimate in Lemma~\ref{clt} with scale
$\sqrt{n-k-b}$ and common centering. The change in mean on this
scale is $o(1)$ and the covariance ratio tends to one.
Complete the zero counts using the true total at the last step.
Invalid rounded counts may be sent to arbitrary actions, as their
probability is $o(1)$. Given counts, the within-interval times
and order are generated independently with the conditional uniform
law. In particular no future endpoint is needed to simulate the
first $m-1$ intervals. The bounded loss makes the simulation
error $o(1)$ uniform over the policy and the parameter grid.

Thus any value policy produces a right rule with grid risk at
most its worst-case scaled competitive loss plus $o(1)$.
Delaying this rule one step discards its last action, the only
one observing the endpoint. The resulting left rule extends
from the parameter grid to $[0,B]$ with $o(1)$ extra loss by
the uniform continuity estimate of Section~\ref{grid}.
It follows that $\liminf_k D_{\card}(k)\ge V(G)-B/m$.
Take $m\to\infty$ and then the supremum over $G$.

\section{An online implementation on arbitrary lists}\label{lift}

Here we establish the reverse comparison. We keep $B$ large and
fixed as $k\to\infty$, and again put $s=\sqrt k$. By padding take
$n\ge k^4$. For analysis only, scale the list to
$v_1\ge\cdots\ge v_n\ge0$, $\sum_{i\le k}v_i=k$, with indices
the true ranks after tie breaking. In particular $v_i\le k/i$
for $i\le k$ and $v_i\le1$ thereafter. The algorithm uses
ratios of observed scores and does not require the scale.
Use independent uniform arrival times $U_i$.

\subsection{The initial sample and a random anchor}

Use an initial time interval of length $\eps=B^{-4/3}$. Make no selections before $1/k$. At an
arrival at time $1/k\le t\le\eps$, provisionally take it if its relative
rank is at most $\lceil kt\rceil$. Stop these selections at
$\lfloor k/2\rfloor$. Write $P$ for the resulting set.
Let $T$ consist of the true top $k$ arriving in this interval.
For a set $A$ put $v(A)=\sum_{i\in A}v_i$.

\begin{lemma}\label{pilot}
With absolute constants,
\[
 \E[|P\triangle T|+v(T\setminus P)]\le C(1+\sqrt{\eps k}).
\]
\end{lemma}
\begin{proof}
First ignore the cap. For a fixed $t$, include all items whose
times are at most $t$. Among them the number of discrepancies
between top $k$ membership and the first $\lceil kt\rceil$ ranks
is bounded by $|H_t-\lceil kt\rceil|$, where $H_t$ counts the
top $k$. The expected number of erroneous arrivals in $dt$ is
the expected discrepancy count times $dt/t$. This follows item
by item since conditional on inclusion its time is uniform on
$[0,t]$, and the comparison uses only the included set.
For $t\ge1/k$ integration of $(\sqrt{kt}+1)/t$ costs
$O(1+\sqrt{\eps k})$. Skipping arrivals before $1/k$ costs at most one in each of expected
count and value. This avoids a dependence on $n$ from early records.

For $i\le k/2$, rejection after $1/k$ conditional on time $t$
requires $\mathrm{Bin}(i-1,t)\ge\lceil kt\rceil$, of probability
at most $e^{-c kt}$ by a Chernoff bound. The integrated rejection
probability is $O(1/k)$, so these items cost $O(1)$ in expected
lost value. All other top items have value at most two.
Finally the cap can bind only if $|T|>k/4$ or the uncapped
discrepancies number at least $k/4-1$. The first event has
exponentially small probability, the second is covered by Markov's
inequality, and the extra count and value lost are each at most $k$.
\end{proof}

Independently choose an integer $J$ uniformly among those in
\[
 I=[\eps(k-2Bs/3),\ \eps(k-Bs/3)].
\]
Use the $J$th best item of the sample as an anchor. Its unknown
true rank is $j$. Later items better than this anchor are called
high. Put $h=j-1$, $d=(k-h)/s$. Define the central set of
possible anchor ranks by
\begin{equation}\label{central}
 \mathcal J=\{j:B/3-B^{5/6}\le (k-j+1)/s\le
                                 2B/3+B^{5/6}\}.
\end{equation}
It is contained in $0\le d\le B$ for sufficiently large $B$.
For missing sample ranks we may stop accepting. Such events have
exponentially small probability.

\begin{lemma}[Removing the sampling bias]\label{anchor}
For any nonnegative random costs $Z_j$ defined for fixed anchors,
\begin{equation}\label{domination}
 \E[\ind_{\{j\in\mathcal J\}}Z_j]\le
 (1+6B^{-1/6}+o_k(1))
 \sup_{i\in\mathcal J}\E[Z_i\mid U_i\le\eps].
\end{equation}
Moreover, extending the list by zeros if needed,
\begin{equation}\label{tails}
 \limsup_k \E[(B+|d|)\ind_{\{j\notin\mathcal J\}}]
 \le C B e^{-cB^{1/3}}
\end{equation}
for absolute constants $C,c>0$.
\end{lemma}
\begin{proof}
In \eqref{domination} each $Z_i$ uses the rule for anchor $i$,
with its actual sample rank as $J$, and no independent choice
of $J$ remains in it. Conditional on the sample, each included
anchor has weight at most $1/|I\cap\mathbb Z|$. Summing gives
the factor $\eps|\mathcal J|/|I\cap\mathbb Z|$.
For \eqref{tails}, conditional on $J$, the index $j$ is a sum
of $J$ independent geometric waiting times with success probability
$\eps$. Its mean is $J/\eps$ and its variance is
$J(1-\eps)/\eps^2$. For fixed $B$, the centered variable divided
by $s$ converges to $N(0,(1-\eps)/\eps)$ uniformly over choices
of $J$ by the ordinary central limit theorem, since $J/(\eps k)\to1$.
Its second moments are uniformly bounded for fixed $B$.
The distance from the possible mean range to either outer edge
in \eqref{central} is at least $B^{5/6}-o(1)$ on this scale.
The normal tail bound and Cauchy--Schwarz give \eqref{tails}.
We also use $\Pr(j\notin[3k/4,5k/4])\le e^{-c_B k}$, directly
from the binomial tail bound.
\end{proof}

\subsection{Protecting large scores and estimating the profile}

Let $\ell=\lceil k^{1/3}\rceil$. A second reference item is the
$\lfloor\eps\ell/2\rfloor$th best in the initial sample. Write
$r$ for its true rank. Reserve $\ell$ slots for later items
above this second reference. These priority items are all taken
until that reserve is full. All remaining selections, including
the initial ones, use the other $k-\ell$ slots. With probability
$1-O_B(e^{-c_B\ell})$ we have $\ell/4\le r\le\ell$ by binomial
tails. Then the reserve suffices. Every later high item is proposed
for acceptance. Additional proposals below the anchor will use
only comparisons with sample items. The nonpriority proposals are
taken in order until their budget is exhausted. For analysis we
continue the proposal process even after that time.

For a fixed central $j$, let $r_0=\lfloor\ell/2\rfloor$ and define
\[
 c_j=\frac{\sum_{r_0<i<j}v_i}{j-1-r_0},\qquad
 G_j(a)=\frac{1}{s c_j}\sum_{l=1}^{as}v_{j+l},\quad 0\le a\le B .
\]
Sums with fractional limits use linear interpolation from integer
limits, and $G_j=0$ if $c_j=0$. We have $v_{j+l}\le c_j\le1+o(1)$
and $G_j\in\G_B$. Estimate $c_j$ by $\widehat c$ averaging the
sample values strictly between the two references. Estimate $G_j$
by
\[
 \widehat G(a)=\frac{1}{\eps s\,\widehat c}
                 \sum_{l=1}^{\eps as}\widehat v_l ,
\]
where $\widehat v_l$ are the successive sample values below the
anchor, with the same zero convention and zero padding. This
profile too belongs to $\G_B$. In a degenerate sample with
insufficient reference items, inconsistent order or empty averaging
range, use no further proposals.

\begin{lemma}\label{learn}
For fixed $B$ and a fixed central anchor conditioned only on
$U_j\le\eps$, uniformly over lists and anchors,
\[
 \widehat c-c_j=o_{\Pr}(1),\qquad
 c_j\|\widehat G-G_j\|_\infty=o_{\Pr}(1).
\]
The conditional mean value $c'$ of the unseen nonpriority high
items given the sample also satisfies $c'-c_j=o_{\Pr}(1)$.
Here an empty mean can be set to zero.
\end{lemma}
\begin{proof}
For ranks above the anchor the inclusion indicators are still
independent Bernoulli variables of mean $\eps$. For the deterministic
range $r_0<i<j$, the variance of the sampled value sum is at most
$\sum v_i^2=O(k^2/\ell)$ on that range, by $v_i\le k/r_0$ and
the normalized sum. Changing $r_0$ to $r$ costs $o_{\Pr}(k)$
since $r-r_0=O_{\Pr,B}(\sqrt\ell)$ and $r\ge\ell/4$ with high
probability. Counts concentrate about their means by the same
argument. The sampled and complementary averages thus differ
from $c_j$ by $o_{\Pr}(1)$.

For ranks $j+1$ through $j+\lceil 2Bs\rceil$, the maximum
deviation over prefixes of their sampled count from $\eps$ times
length is $O_{\Pr,B}(\sqrt s)$ by the martingale maximal inequality.
The analogous weighted discrepancy has the same order since
these values are bounded by two. Inverting the count estimate
changes each desired prefix length by $O_{\Pr,B}(\sqrt s+1)$.
Hence $\|\widehat c\widehat G-c_j G_j\|_\infty=o_{\Pr}(1)$,
which implies the claim since $\|\widehat G\|_\infty\le B$.
\end{proof}

\subsection{Implementing the bridge decisions}

Fix $m$ and $\eta>0$. Use the finite mixture of left rules from
Section~\ref{grid}, with continuous mixing weights, chosen for
$\widehat G$. At the true profile $G_j$ this mixture has worst-case
Gaussian risk at most $C(B)+B/m+\eta$. Use the jittered high
counts \eqref{obs} at the interior grid times. Counts before
$\eps$ can be recovered from the saved sample after the anchor
has been chosen. Generate the actions for earlier intervals
retroactively and use only the parts of the intervals after
$\eps$ for new proposals.

For action $a_i$, propose every arriving item below the anchor
and above the $\lceil\eps s a_i\rceil$th sampled item below the
anchor. Use no band proposals for zero action or a missing
threshold. Cap these proposals separately in each interval at
$\lceil Bs/m\rceil$ to bound their total even on rare samples.
Write $N$ and $W$ for their total number and value before applying
the overall budget. For fixed central $j$ conditional on its
inclusion, for fixed $B,m$,
\begin{equation}\label{band}
 N/s\le \bar a+o_{\Pr}(1),\qquad
 W/s\ge c_j\left(\frac1m\sum_{i=1}^m G_j(a_i)-\eps B\right)
                    -o_{\Pr}(1),\qquad
 \bar a=\frac1m\sum_i a_i.
\end{equation}
Indeed, use the uniform prefix estimates in Lemma~\ref{learn}
also for the arrivals in each interval intersected with
$[\eps,1]$, replacing $\eps$ there by the length of that
intersection. The chosen sample threshold has population offset
$a_i s+o_{\Pr}(s)$ uniformly over positive actions. Each cap
therefore removes at most $o_{\Pr}(s)$ items. The total omitted
length is $\eps$. These estimates are uniform over actions
chosen using the sample and grid observations. The errors in
\eqref{band} can be taken in $L^1$, since the capped counts
divided by $s$ and the values per item are bounded for fixed $B$.

Put $Z_j=\reg_{G_j}(d,a)$, interpreting the vector as interval
rates. For central anchors we have
\begin{equation}\label{play}
 \E[c_j Z_j\mid U_j\le\eps]
       \le (1+o(1))(C(B)+B/m+\eta)+o(1).
\end{equation}
To verify this without conditioning the high counts on the fitted
profile, couple the choice of finite rule to the mixture at the
deterministic $G_j$ using the same uniform seed and cumulative
weights. If $c_j$ stays bounded below, the probability of a
different choice tends to zero by Lemma~\ref{learn} and uniform
continuity. If $c_j\to0$, the weighted loss is at most $c_j B$.
These alternatives give the uniform conclusion by subsequences.
For the deterministic mixture, the high counts under the single
inclusion conditioning have exactly the law in Lemma~\ref{clt}.
The left rule never uses the endpoint. This proves \eqref{play}.

\subsection{Charging the rejected proposals}

We give details of the budget comparison since the largest value
can be as large as $k$. Work first on the sample event
\[
 3k/4\le j\le5k/4,\quad \ell/4\le r\le\ell,\quad J\le k/4 .
\]
Its complement costs $o(s)$ in expected regret, even with the
trivial bound $k$. For actual anchors in this event, $c'$ is
bounded by an absolute constant, since there are at least
$3k/4-\ell-J-1$ unseen nonpriority high items and the total of
the first $5k/4$ values is at most $5k/4$ up to rounding.

Let $T_j$ be the sampled high items, and put $e=|P\triangle T_j|$.
The total number of nonpriority proposals including $P$ is at
most $h+e+N$. At most
\[
          (N-ds)_+ + e+\ell
\]
are discarded. Conditional on the sample, the pooled times of
unseen nonpriority high items, the other arrivals and the rule
randomness, the identities at these pooled times remain uniformly
permuted. The proposals use only the high counts and the initial
sample thresholds. Thus each discarded high item has conditional
expected value $c'$. Each discarded band item has value at most
$c'$. There is no discard from $P$ or from the priority stream.
The conditional expected discard cost is at most $c'$ times the
displayed count. This conditioning also fixes the anchor and
all sample events being used.

For $j\in\mathcal J$ the offline value is at most the high sum
plus $s c_j G_j(d)+v_j$, where the final term allows for the
anchor itself. Before discards, the proposals have value at least
the high sum minus $v(T_j\setminus P)$ plus $W$.
Thus, charging $v(T_j\setminus P)+O(e+\ell+1)$ in unscaled
units, the remaining expected regret divided by $s$ is bounded
by the expectation of
\[
   c_j G_j(d)-W/s+c'(N/s-d)_+ .
\]
By \eqref{band} and Lemma~\ref{learn} this is at most
$c_j Z_j+c_j\eps B$ plus errors vanishing in expectation.
More precisely one uses the positive parts of the two errors
in \eqref{band} and the absolute error of $c'$ clipped at an
absolute bound valid on the sample event. Their expectations
vanish under fixed-anchor inclusion. Since these bounds and
$Z_j$ are nonnegative, \eqref{domination} transfers them to the
actual central anchors. No signed error is multiplied by an
upper bound on a sampling density.

For a noncentral $j$ in the sample event, the offline excess over
the high sum is at most $2s|d|+2$ and $N\le Bs+m$.
Using the same discard estimate and dropping the band reward gives
an extra charge $O(s(B+|d|)+m+1)$ beyond the sample errors.
Equation~\eqref{tails} controls its expectation.

Finally, $T_j$ and $T$ are nested, $|T_j|=J-1$, and their
difference consists of items of value at most two on the sample
event. Since $|T|\sim\mathrm{Bin}(k,\eps)$ and
$|J-\eps k|\le\eps Bs+1$, Lemma~\ref{pilot} gives
\[
 \E\big[\ind_{\text{sample event}}(e+v(T_j\setminus P))\big]
       =O(1+s\sqrt\eps+\eps Bs).
\]
Combining the bounds, first sending $k\to\infty$ at fixed
$B,m,\eta$, then $m\to\infty$ and $\eta\downarrow0$, gives
\begin{equation}\label{upper}
 \limsup_k D_{\card}(k)
 \le(1+6B^{-1/6})C(B)+
       O(\sqrt\eps+\eps B+B e^{-cB^{1/3}}).
\end{equation}
For a uniform bound on $C(B)$ use $a_t=Y_t/t$ clipped to
$[0,B]$. Its expected absolute deviation from $d$ is at most
$\sigma(t)\E|Z|$ for a standard normal $Z$. The loss is at most
twice the integral of the absolute deviations, which is integrable
uniformly in $B$. Equations \eqref{lower} and \eqref{upper} prove
the value formula. We give an effective bound for the sharper
rate of Theorem~\ref{approx} below.

\paragraph{A positive lower bound.}
For $B=2$, $G(a)=a/2$ and an equal prior on $d=0,2$ the loss
is half the absolute error of the integrated rate. At either
endpoint this is the integral of the pointwise half-errors.
Conditional on $Y_t$ the earlier bridge is independent of $d$,
so the best binary decision has error $\Phi(-1/\sigma(t))$.
Thus
\begin{equation}\label{positive}
 \C\ge\int_0^1\Phi\big(-\sqrt{t/(1-t)}\big)\,dt>0,
\end{equation}
where $\Phi$ denotes the standard normal distribution function.

\subsection{An explicit truncation error}

For completeness one can bound the error without any unknown
constant from the secretary reduction. For $0<\tau<1$ and
$0<r<B/3$ we claim
\begin{align}
 \C\le (1+6r/B) C(B)&+\tau B+2\sqrt\tau \notag\\
 &+2B e^{-r^2\tau/2}+2\tau^{-1/2}\phi(r\sqrt\tau).
 \label{explicit}
\end{align}
Here $\phi$ is the standard normal density. This yields the rate
in Theorem~\ref{approx} with $\tau=B^{-4/3}$,
$r=B^{2/3}\sqrt{8\log B}$ for large $B$.

Consider a game on $[0,H]$ with $H>B$, extending its profile
with slope one on the left and zero on the right. Compute real
rates, clipping to $[0,H]$ at the end. This can only improve loss
by the slope bounds. Play $Y_t/t$ up to time $\tau$. At $\tau$
choose a reference $z=Y_\tau/\tau-U$, where $U$ is independently
uniform on $[B/3,2B/3]$. Use the local profile
$G_z(x)=G(z+x)-G(z)$ on $[0,B]$ and observations $Y_t-tz$.
Run a near-optimal left rule for this profile on the saved past
and the incoming observations, using its rate plus $z$ from
$\tau$ onward. By Section~\ref{grid}, rules for all profiles
can be chosen measurably with risk at most $C(B)+\eta$ for
arbitrarily small $\eta>0$.

Write $e=Y_\tau/\tau-d$. When $|e|\le r$ the reference lies in
$[d-2B/3-r,d-B/3+r]$ and $0\le d-z\le B$. For fixed $z$ there,
using the shifted rule throughout would give exactly the local
loss at parameter $d-z$. Its expectation before any conditioning
is at most $C(B)+\eta$. The conditional density of $z$ given
the path is bounded by $3/B$. Integrating the nonnegative local
loss over the displayed interval bounds its good-event contribution
by $(1+6r/B)(C(B)+\eta)$. Replacing the first $\tau$ units of
play costs at most $\tau B+\int_0^\tau|Y_t/t-d|\,dt$. Indeed
changing rates changes loss by at most their $L^1$ distance,
by monotonicity and the slope bounds applied separately to
increases and decreases.

On the complementary event, bound loss by the distance to
constant play $d$, at most
$\int_0^\tau|Y_t/t-d|\,dt+B+|e|$.
The initial integral has expectation at most $2\sqrt\tau$ and
$e$ is normal with variance at most $1/\tau$.
The normal tail bound and truncated first moment, followed by
$\eta\downarrow0$, prove \eqref{explicit} uniformly in $H$.

\section{The rank constant}\label{ranks}

\subsection{An exact scalar state}

We recall the standard reduction of Buchbinder, Jain and Singh
\cite[Observation~1]{BJS}, also proved in \cite[Lemma~B.1]{ABHM}.
For a rank policy, the largest guaranteed ratio is exactly the
optimal expected number of top-$k$ hits divided by $k$. One
direction follows from a list with $k$ ones and the rest zero
(or its strict perturbations). For the converse, relative ranks
at successive times are independent uniforms on $\{1,\ldots,i\}$.
Their history up to $i$ is independent of the unordered set of the
first $i$ items. Given relative rank $r$ at step $i$ the posterior
hit probability is $\Pr(H_i\ge r)$, with $H_i$ hypergeometric,
counting top items among the first $i$ positions. Expected hits
can be optimized using these conditional rewards and the remaining
budget. Dynamic programming therefore gives a relative-rank
cutoff at each state. For such a rule, the acceptance probability
decreases weakly with absolute rank. Indeed, condition a specified
item to appear at a fixed position. The earlier relative permutation
is independent of the unordered earlier set, and the specified
item's relative rank increases stochastically with its absolute
rank by sampling the same subset of positions in the ordered
list of the other items. Hence the mean acceptance probability
on each of the first $j\le k$ ranks is at least the mean on the
first $k$. For $j>k$ use the first $k$ alone. Decomposing
nonnegative decreasing scores into prefix indicators proves
the converse.

Relax the budget by charging one lost hit for every acceptance
over $k$. This gives exactly the same minimal expected number of
misses plus overflows, since truncating a relaxed policy to its
first $k$ choices loses at most the charge. Cutoffs may be
restricted to $[0,\min(k,i)]$ since larger ranks never hit.
For a real cutoff $a$ randomize between adjacent integers with
mean $a$. Conditional on the past, the acceptance indicator $I_i$
has mean $a/i$ and the expected misses at step $i$ are
$\E(H_i-a)_+/i$. The latter identity uses the piecewise linear
interpolation of the integer rewards.

Let $\delta=1/n$, $t=i/n$, $s=\sqrt k$ and let $x$ before a
step denote previous acceptances minus $k(t-\delta)$, divided
by $s$. With $a=kt+st u$ the state increment and scaled expected
running cost are
\begin{equation}\label{step}
 \Delta x=\frac{I_i-k\delta}{s},\quad
 \E[\Delta x\mid\text{past}]=\delta u,\quad
 \delta\,g_{k,t}(u)=\delta\,\E\pos{\frac{H_i-kt}{st}-u}.
\end{equation}
The terminal cost is $x_+$. The infimum of this scaled cost
is the finite-horizon version of $D_{\ord}(k)$.

\subsection{The limiting equation}

For $n\ge k^4$ and $t$ in a fixed compact subinterval of $(0,1)$,
\begin{equation}\label{gconv}
 g_{k,t}(u)=g_t(u)+o(1),\qquad
 g_t(u)=\E(\sigma(t)Z-u)_+,
\end{equation}
uniformly in $u,t,n$. Indeed the $k$ distinguished positions
can be coupled to sampling with replacement with error probability
$O(k^2/n)$. For the resulting binomial, the central limit theorem
along every convergent subsequence of times, together with bounded
second moments on the scaled level, gives convergence in mean
absolute distance under quantile coupling. The positive part is
$1$-Lipschitz. At all steps $g_{k,t}(0)\le\sigma(t)$ by the
hypergeometric variance bound, and
$g_{k,t}(u)\ge(-u)_+$ by Jensen's inequality.

The solution of \eqref{ode} exists and is unique. In reverse
time $z=1-t$ set $p(z)=q(1-z)^2$. It satisfies
\[
  p(0)=0,\qquad p'=1+2\sqrt{z/(1-z)}\sqrt p.
\]
Existence on compact intervals follows from continuity (extending
the square root by zero for negative arguments), and $p(z)\ge z$.
The difference of two solutions satisfies a linear equation
with coefficient bounded by $1/\sqrt{1-z}$, giving uniqueness.
The same integrable bound applied to the growth of $1+p$
gives a finite limit at one. Thus $q(t)\ge\sqrt{1-t}$.

Let $\phi$ denote the standard normal density and put
\[
 v(t,x)=\E(x+q(t)Z)_+ .
\]
Then $v_x=\Phi(x/q)$, $v_{xx}=\phi(x/q)/q$ and
$v_t=q'\phi(x/q)$. Direct minimization yields
\begin{align}
 0&=v_t+\tfrac12 v_{xx}
      +\inf_{u\in\R}\{g_t(u)+u v_x\},\label{hjb}\\
 u^*(t,x)&=-\sigma(t)x/q(t),\qquad
 \inf_{u\in\R}\{g_t(u)+u v_x\}=\sigma(t)\phi(x/q).
 \nonumber
\end{align}
The terminal data are $v(1,x)=x_+$.

\subsection{Verification in the discrete problem}

We justify using \eqref{hjb} without assuming convergence of
optimal controls. Write $x_i$ for the state after step $i$.
On a fixed interior interval all derivatives needed for Taylor
expansion of $v$ through second order in time and third order in
space are bounded uniformly in $x$. Conditional on the past,
\[
 \E[(\Delta x)^2\mid\text{past}]
   =\delta(1+u/s)+O(k\delta^2(1+|u|/s)),\qquad
 |\Delta x|\le 2/s .
\]
For policies with $\sum_i\delta\,\E|u_i|=O(1)$ on the interval,
Taylor expansion about $(t,x_{i-1})$, using \eqref{gconv}, gives
\begin{align}
 &\sum_i\E\left[\delta g_{k,t}(u_i)
               +v(t,x_i)-v(t-\delta,x_{i-1})\right]\notag\\
 &\qquad=\sum_i\delta\,\E\left[
   g_t(u_i)+v_t+u_i v_x+\tfrac12 v_{xx}\right]+o(1)
      \ \ge -o(1),\label{verification}
\end{align}
where the derivatives are evaluated at $(t,x_{i-1})$.
The sum of the third moment errors is $O(1/s)$ times the sum
of second moments. The latter is bounded by the displayed estimate.

The policy $u=0$ throughout has bounded cost, by integrability of
$\sigma$ and the variance of the acceptance count. Hence a
near-optimal policy has bounded cost. Its integrated expected
negative drift is bounded by running cost, and its integrated
expected positive drift is bounded by that negative part plus
terminal cost, using $\E x_n=\sum_i\delta\,\E u_i$. Thus
\eqref{verification} applies. Take grid points $t_0,t_1$ tending
to $\alpha,1-\alpha$ for $0<\alpha<1/2$. Up to $t_0$, the
expected running cost is at least $(-\E x_{nt_0})_+$.
Adding $\E v(t_0,x_{nt_0})$ gives at least $v(t_0,0)$ by
convexity and the slope bounds. After $t_1$, remaining running
cost plus terminal cost is in conditional expectation at least
$(x_{nt_1})_+$ by the same drift bounds. This differs from
$v(t_1,x_{nt_1})$ by at most $q(t_1)\phi(0)$. Telescoping
\eqref{verification} yields the required lower bound on sending
$\alpha\downarrow0$.

For the converse use zero drift on the outer intervals and in
the middle project $u^*(t,x)$ onto the feasible drift interval.
The latter contains zero and contains $[-c_\alpha s,c_\alpha s]$
in the middle for some $c_\alpha>0$. Thus $xu\le0$ and
$|u|\le C_\alpha |x|$. By the conditional second moment estimate,
\[
  \E x_i^2\le (1+C_\alpha\delta)\E x_{i-1}^2+C_\alpha\delta ,
\]
so the second moments are uniformly bounded for fixed $\alpha$.
Clipping therefore costs $o(1)$ in the integrated Hamiltonian
by its Lipschitz bound in $u$ and the second moment tail estimate
for $\E[|x|\ind_{\{|x|>c'_\alpha s\}}]$. Equality up to $o(1)$
holds in \eqref{verification}. The outer running costs are
$O(\sqrt\alpha)+o(1)$ by summing $\delta\sigma(t)$, and each
outer state increment has mean absolute size at most
$\sqrt{\alpha+o(1)}$ over that whole interval by its variance.
Using the slope bound for $v$ and $x_+\le v(t,x)$ now gives
the upper bound $v(0,0)$ on passing to the two limits.
All errors were uniform for $n\ge k^4$. This proves
$\lim_k D_{\ord}(k)=q(0)\phi(0)$.

\subsection{The Bessel zero}\label{bessel}

We evaluate $q(0)$ explicitly. Set $t=\cos^2\theta$,
$Q(\theta)=q(\cos^2\theta)$ and
$z=Q(\theta)+\sin\theta\cos\theta$ for $0\le\theta\le\pi/2$.
Equation \eqref{ode} becomes
\[
  Q'=2\sin^2\theta+\frac{\sin\theta\cos\theta}{Q},
  \qquad
  \frac{dz}{d\theta}=1+\frac{\sin\theta\cos\theta}{Q}
                     =\frac{z}{Q}.
\]
Thus $z$ increases from zero to $q(0)$ and the inverse satisfies
\[
 \frac{d\theta}{dz}=1-\frac{\sin\theta\cos\theta}{z}.
\]
The function $f(z)=\tan\theta(z)$ therefore solves
$f'=1+f^2-f/z$ with $f(0)=0$. Write
$J_0(z)=\sum_{j\ge0}(-z^2/4)^j/(j!)^2$.
Since $J_0''+J_0'/z+J_0=0$, the function $-J_0'/J_0$ solves
the same equation up to its first pole and is zero at the origin.
For two such solutions $f_1,f_2$,
$[z(f_1-f_2)]'=(f_1+f_2)z(f_1-f_2)$, proving uniqueness
from zero. A positive zero of $J_0$ is simple by uniqueness at
an ordinary point of its linear equation. As $f$ first diverges
at $z=q(0)$, this endpoint is exactly the first positive zero
$j_{0,1}$ of $J_0$. In particular
\begin{equation}\label{rankvalue}
  \K=\frac{j_{0,1}}{\sqrt{2\pi}}\simeq 0.95938659 .
\end{equation}
The decimal is included only for orientation.

\begin{corollary}[Top-$k$ hits]
For any sequence $n\ge k^4$, the maximum expected number of
global top-$k$ items selected with $k$ choices and relative
ranks is
\[
  k-\frac{j_{0,1}}{\sqrt{2\pi}}\sqrt{k}+o(\sqrt k).
\]
\end{corollary}
\begin{proof}
Use the finite-horizon reduction of Section~5.1 and the
uniform error bounds in Section~5.3. The condition $n\ge k^4$
is a convenient sufficient condition for the coupling there.
\end{proof}

\section{A strict advantage from scores}\label{gap}

We finish by constructing a rate for every $G$ at risk strictly
below $\K$, uniformly in $B$. Extend $G$ with slope one to the
left and slope zero to the right. Every such profile has the form
\begin{equation}\label{kinks}
 G(x)=\int_{[0,B]}\min(x,z)\,\mu(dz)
\end{equation}
for a probability measure $\mu$, obtained from the decreases
of the slope including the endpoints. We may design real-valued
rates and clip at the very end. Raising a negative rate to zero
gains its full increment in reward and costs at most that much
in overflow. Reducing a rate above $B$ has no reward cost.

\subsection{A profile-independent rate}

Let $h(t)=\sigma(t)/q(t)\le 1/\sqrt t$. Define
\begin{equation}\label{innov}
 M_t=Y_t-\int_0^t Y_v/v\,dv,\qquad
 X_t=-\int_0^t\exp\left(-\int_v^t h(u)\,du\right)dM_v,
 \qquad a_t=Y_t/t-h(t)X_t .
\end{equation}
All are observable without $d$. Here and below endpoint rates
can be defined arbitrarily. The integral of $|Y_v|/v$ is finite
almost surely by its expectation. The process $M$ is standard
Brownian motion in its own filtration. For a direct check,
represent $\mathbb B_t=W_t-tW_1$ using standard Brownian motion
$W$. Then
\[
 M_t=W_t-\int_0^t W_v/v\,dv
     =\int_0^t(1-\log(t/v))\,dW_v .
\]
The covariance at $s\le t$ is $s$, since on $(0,s)$ the kernel
for $t$ differs from that for $s$ by a constant and the latter
has integral zero and squared integral $s$. All integrals
against $M$ use deterministic kernels. In particular, integrating
$d(Y_t/t)=dM_t/t$ from $t$ to $1$ yields
\[
 Y_t/t-d=-\int_t^1 dM_v/v .
\]
This identity also follows by ordinary integration by parts on
$[t,1]$. Thus $Y_t/t-d$ and $X_t$ are independent.
Since $dX_t=-h(t)X_t\,dt-dM_t$,
\begin{equation}\label{state}
  X_t=\int_0^t a_v\,dv-Y_t,\quad
  w(t):=\E X_t^2,\quad w'=1-2hw,\quad w(0)=0 .
\end{equation}
Consequently $a_t-d$ is centered normal with standard deviation
\[
  b(t)=\sigma(t)\sqrt{1+w(t)/q(t)^2},
\]
and $\int_0^1a_t\,dt-d=X_1$. These identities hold at the
terminal time by continuity of the state and integrability of
the rate, since $b(t)\le\sigma(t)+h(t)\sqrt{t}$.

For $Z$ standard normal put $L_b(u)=\E(bZ-u)_+$ for $u\ge0$.
Formula \eqref{kinks} gives the risk of \eqref{innov} as
\begin{equation}\label{risk}
 \phi(0)\sqrt{w(1)}+
    \int_0^1\int L_{b(t)}(|d-z|)\,\mu(dz)\,dt .
\end{equation}
Indeed, for each hinge the linear part cancels in expectation
and the remaining difference is the normal overshoot. Using
$L_b(u)\le b\phi(0)$ bounds \eqref{risk} by $\K$ exactly, since
\[
 \frac{d}{dt}\sqrt{q(t)^2+w(t)}
   =-\sigma(t)\sqrt{1+w(t)/q(t)^2}=-b(t)
\]
by \eqref{ode} and \eqref{state}.

\subsection{Using the profile}

Let $z_*$ be a $4/5$-quantile of $\mu$, with mass at least $4/5$
on its left including the point and at least $1/5$ on its right
including the point. Change the rate on the first half by
\[
 \widetilde a_t=a_t-\tfrac14
       \ind_{\{0<t\le1/2,\ a_t\ge z_*+1/4\}} .
\]
The state used to compute $a_t$ remains the one in \eqref{innov}.
Write $D=\int_0^1(a_t-\widetilde a_t)\,dt\in[0,1/8]$.
This decreases integrated reward by at most $D/5$ because the
slope beyond $z_*$ is at most $1/5$. It saves at least
$D\ind_{\{X_1\ge1/8\}}$ in overflow.

For each $0<t\le1/2$ the normal variables $a_t-d$ and $X_1$ have
nonnegative covariance. Both are integrals against $M$.
The kernel for $X_1$ is negative. The kernel for $a_t-d$ is
positive before $t$ and negative after $t$, so the sign requires
a comparison. In detail let
$K(t,v)=\exp(-\int_v^t h(u)\,du)$ for $v\le t$. Then
\begin{equation}\label{cov}
 \operatorname{Cov}(a_t-d,X_1)=
   \int_t^1 K(1,v)\frac{dv}{v}-h(t)K(1,t)w(t).
\end{equation}
We need the sign only for $0<t\le1/2$. In that range,
$K(1,v)\ge K(1,t)$ for $v\ge t$, and
$w(t)\le t$. Using
$q(t)^2=1-t+2\int_t^1 \sigma(v)q(v)\,dv$, we have
$q(t)^2\ge 1-t+(1-t)^2$ by $q(v)\ge\sqrt{1-v}$.
It follows that
\[
 h(t)w(t)\le\sqrt{\frac{t}{2-t}}\le1/\sqrt3
           <\log 2\le\log(1/t).
\]
Thus \eqref{cov} is positive on the required interval.
By conditioning a bivariate normal on one coordinate, upper
tails are then positively correlated. Furthermore
\[
 w(1)=\int_0^1 K(1,v)^2\,dv
 \ge\int_0^1 e^{-4(1-\sqrt v)}\,dv\ge 3/8 .
\]
Hence $\Pr(X_1\ge 1/8)>2/5$, using $\phi(0)<2/5$.
Integrating the tail correlation proves that the net risk
improvement is at least $\E D/5$ for every $d$.

If $d\ge z_*-1/2$, then $b(t)\ge1$ throughout the first half,
so $\Pr(a_t\ge z_*+1/4)\ge\Phi(-3/4)>1/5$ there. Consequently
$\E D/5\ge1/200$. If $d<z_*-1/2$, use the slack already in
\eqref{risk}. For $z\ge z_*$ and $t\le1/2$ it is at least
\[
 L_{b(t)}(0)-L_{b(t)}(|d-z|)\ge
       \int_0^{1/2}\Phi(-u/b(t))\,du\ge 3/20 .
\]
Multiplying by the mass $1/5$ and length $1/2$ gives $3/200$.
Clipping the modified rate preserves these improvements. This
proves the separation in Theorem~\ref{main}.

\section{Interpretation}

The constants describe a worst-case comparison over arbitrary
nonnegative lists in random order. In the rank problem the
conditional uncertainty about top membership remains even when
the budget is on track. The value player learns how much the
marginal scores change within a band of order $\sqrt k$.
The policy in Section~\ref{gap} uses only one quantile of this
change to obtain a strict advantage in the limiting experiment.
The full characterization permits the entire profile.

The value constant is specified by a variational problem. A
short scalar formula or a tight numerical evaluation would be
useful. The approximation by decision trees is intended to
identify the minimax limit and makes no efficiency claim. The
results also leave open the finite-$k$ range in which the
separation first occurs.

\medskip
\noindent\small\textit{Provenance.} AI-generated research manuscript.
Internal mathematical review only. Independent review and formal
verification remain outstanding.

\begin{thebibliography}{9}
\small\raggedright
\bibitem{ABHM}
H. Abdi, K. Banihashem, M. Hajiaghayi and D. Mittal.
On the strong matroid secretary conjecture and beyond.
\href{https://arxiv.org/abs/2609.19118}{arXiv:2609.19118}.

\bibitem{BJS}
N. Buchbinder, K. Jain and M. Singh.
Secretary problems via linear programming. IPCO 2010.
\href{https://www2.isye.gatech.edu/~msingh94/publications/sec-ipco-final.pdf}{Author's copy}.

\bibitem{CCJ}
T.-H. H. Chan, F. Chen and S. H.-C. Jiang.
Revealing optimal thresholds for generalized secretary problem via
continuous LP: Impacts on online K-item auction and bipartite
K-matching with random arrival order. SODA 2015.
\href{https://www.shaofengjiang.cn/soda15.pdf}{Author's copy}.

\bibitem{GST}
N. Gravin, E. Sun and Z. G. Tang.
Online ordinal problems: Optimality of comparison-based algorithms
and their cardinal complexity.
\href{https://arxiv.org/abs/2204.01418}{arXiv:2204.01418}.

\bibitem{K}
R. Kleinberg. A multiple-choice secretary algorithm with applications
to online auctions. SODA 2005.
\href{https://www.cs.cornell.edu/~rdk/papers/MultSec.pdf}{Author's copy}.

\bibitem{QZ}
M. Qiao and W. Zhang. Optimal $k$-secretary with logarithmic memory.
ICALP 2026.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2026.150}{doi:10.4230/LIPIcs.ICALP.2026.150}.
\end{thebibliography}
\end{document}